\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdfauthor={Peter Graham},
  pdftitle={A counterexample to a conjecture of Madlener and Otto}]{hyperref}
\pdftrailerid{}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb{Z}}

\title{A counterexample to a conjecture of Madlener and Otto}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 23, 2026}

\begin{document}
\maketitle
\begin{abstract}
A group is plain if it is a free product of finitely many finite groups and a
free group of finite rank. We give a finite confluent length-reducing
string-rewriting system, with twelve rules on five letters, that presents a
group that is not plain. This disproves a conjecture of Madlener and Otto that
such systems present exactly the plain groups; we do not settle it for alphabets
closed under inverses. Our group is the free product of an infinite cyclic group
and $H=C_4*_{C_2}S_3$, the amalgam of a cyclic group of order four and the
symmetric group on three points over a subgroup of order two. The construction
starts from work of Carvalho, who proved that $H$ is not plain and described its
shortest words for one set of generators. We also show that $H$ itself refutes a
version of the conjecture, recorded by Diekert, Duncan and Miasnikov, in which
the rules need only lower a weighted length, and both counterexamples are
checked in Lean.

This work has not yet been reviewed by experts. The proofs, Lean formalization,
code and text were produced by AI models from OpenAI and Anthropic, working
under the author's direction.
\end{abstract}
\medskip
\noindent\textit{MSC 2020:} 20F10, 20E06, 68Q42. \textit{arXiv subject:} math.GR.

\section{Introduction}
Some groups can be computed with by a finite list of rules that replace pieces of a word by
shorter ones, where the final word never depends on the order of the replacements. We show
that such a group need not be a free product of finite groups and a free group, contrary to a
conjecture of Madlener and Otto. Our example has twelve rules on five letters.

A string-rewriting system is a finite list of rules $u\to v$ on words over a finite
alphabet. A rule replaces its left side $u$, inside any word, by its right side $v$. The
system is \emph{length-reducing} if every right side is shorter than its left side, and
\emph{confluent} if any two words obtained from the same word can be rewritten to a
common word. It \emph{presents} a group if the monoid of words modulo the rules is
isomorphic to the group. If a system is length-reducing and confluent, every element of the monoid is represented
by exactly one word to which no rule applies~\cite[Section~2.1]{ep22}, so words can be
compared by rewriting them as far as possible. We write $\varepsilon$ for the empty word.

A group is \emph{plain} if it is a free product of finitely many finite groups and a free
group of finite rank. Madlener and Otto~\cite{mo} stated one conjecture about three classes
of systems: the groups presented by each class are exactly the plain groups. The classes are
the finite confluent length-reducing systems, the \emph{monadic} ones among them,
whose right sides have at most one letter, and the \emph{2-monadic} ones, whose left sides
also have at most two letters. The 2-monadic case was already known, as a theorem of
Avenhaus, Madlener and Otto~\cite{amo}. Eisenberg and Piggott~\cite{ep19} later proved the
monadic case, which Gilman~\cite{gilman} had conjectured in 1984. We show that the conjecture is false for the full length-reducing class. Every plain group has
such a presentation~\cite[Section~2.1]{ep22}. What fails is the converse: a group with such
a presentation need not be plain.

\begin{theorem}\label{thm:main}
The group $G=(C_4*_{C_2}S_3)*\Z$, where $C_2$ is generated by the square of a
generator of $C_4$ and by a transposition in $S_3$, is not plain. It is presented by
the confluent length-reducing system on the letters $r,s,R,x,y$ with the rules
\begin{gather*}
rr\to s,\quad rs\to R,\quad rR\to\varepsilon,\quad
sr\to R,\quad ss\to\varepsilon,\quad sR\to r,\quad
Rr\to\varepsilon,\quad Rs\to r,\quad RR\to s,\\
xyxy\to\varepsilon,\qquad yxyx\to\varepsilon,\qquad xysxy\to sxys.
\end{gather*}
\end{theorem}

\begin{corollary}\label{cor:conj}
It is not true that a group is plain exactly when some finite confluent
length-reducing system presents it. Thus the length-reducing part of the conjecture of Madlener and Otto is false.
\end{corollary}

The construction builds on work of
Carvalho~\cite[Theorem~3.2, Corollary~3.3 and Proposition~3.4]{carvalho}, who proved that
$H=C_4*_{C_2}S_3$ is not plain and described its geodesics, or shortest words, in the
generators $r$, $r^{-1}$, $s=r^2$ and $t$, where $t$ is a transposition of $S_3$ other than
$s$: every element of $H$ has a unique geodesic except $sts=tst$, which has two. To break
this tie we add a free generator $x$ and spell $t$ as the two-letter word $xy$, where
$y=x^{-1}t$. The rule $tst\to sts$ then becomes $xysxy\to sxys$, which shortens. Abraham,
Elder, Piggott and Townsend~\cite[Theorem~A and Proposition~3.6]{aept} pass to a free product by
subdividing every edge of a Cayley graph into the same odd number of steps, which gives a
length-reducing system exactly when geodesics are unique; we split only the generator~$t$.

Section~\ref{sec:system} proves that the system is confluent and presents $G$.
Carvalho~\cite[Proposition~3.4]{carvalho} proved that $H$ is freely indecomposable.
Section~\ref{sec:notplain} gives a short direct proof that $G$ is not plain, which is the proof
checked in Lean.

An alphabet is \emph{closed under inverses} if every letter has an inverse that is also a
letter. Madlener and Otto do not require this in the three classes above, and treat systems
with inverse letters separately. Elder and Piggott state the conjecture in the same
way~\cite[Conjecture~2]{ep22}. In the system of
Theorem~\ref{thm:main} no letter is an inverse of $x$ or of $y$, by
Proposition~\ref{prop:inverse}. We do not settle the conjecture for alphabets closed under
inverses. Elder and Piggott proved that case for left sides of length at most
three~\cite[Theorem~3]{ep22}. They also proved that a finite confluent length-reducing
system on such an alphabet gives a Cayley graph with unique
geodesics~\cite[Theorem~A]{ep23}. So a positive answer to the question of Shapiro recalled
there, whether every group with such a Cayley graph is plain, would settle that case.

Diekert, Duncan and
Miasnikov~\cite[Conjecture 3.7]{ddm} record the conjecture that three properties of a
finitely generated group are equivalent: (1)~it is plain, (2)~it has a finite
confluent length-reducing presentation, and (3)~it has a finite confluent
\emph{weight-reducing} presentation, where letters have positive integer weights and
every rule lowers the total weight. In (2) and (3) the alphabet is closed under
inverses, and they attribute the conjecture that~(2) implies~(1) to Gilman.

\begin{proposition}\label{prop:weight}
\begin{enumerate}
\item[\textup{(i)}] The group $H$ is not plain. It is presented by the confluent system
on the generators $r,s,t$ and their
formal inverses $R,S,T$ whose rules are the first nine of Theorem~\ref{thm:main}
together with
\[
tt\to\varepsilon,\qquad tst\to sts,\qquad S\to s,\qquad T\to t.
\]
Every rule lowers the weight when $r,R,s$ have weight one, $S,t$ have weight two and
$T$ has weight three. So $H$ satisfies~(3) and not~(1).
\item[\textup{(ii)}] Property~(3) does not imply property~(1).
\end{enumerate}
\end{proposition}

That $H$ is not plain is Carvalho's theorem; what we add is the weighted system. We do not
settle whether~(3) implies~(2). Carvalho's Question~4.4 asks whether $H$ has a finite
confluent length-reducing presentation, and Carvalho notes that a positive answer would
disprove the conjecture of Madlener and Otto. We do not answer it: our system presents
$H*\Z$.

\section{The system presents the group}\label{sec:system}
\begin{proof}[Proof that the system is confluent and presents $G$]
As in the introduction, let $r$ generate $C_4$, let $s=r^2$, let $t$ be a transposition of
$S_3$ other than $s$, let $x$ generate $\Z$, and let $y=x^{-1}t$. In words, $t$ abbreviates
$xy$, so the last rule reads $tst\to sts$.

No left side contains another. An \emph{overlap} is a word made of two left sides in which
the end of one is the start of the other. It \emph{resolves} if the two words obtained by
applying either rule can be rewritten to a common word. Every rule shortens, so by
Newman's lemma it suffices to check that every overlap resolves. The nine rules on $r,s,R$ give the products
of the nonidentity elements $r,r^2,r^3$ of $C_4$, with $\varepsilon$ for the identity, so
their $27$ overlaps resolve by associativity. These rules do not overlap the last three.
Call $xyxy\to\varepsilon$ and $yxyx\to\varepsilon$ the deletions. When two deletions
overlap, the word alternates between $x$ and $y$, and either deletion gives the alternating
word that starts with the same letter and is four letters shorter. The last rule
overlaps itself only in $tstst$, where the two results reduce by
\[
stsst\to stt\to s,\qquad tssts\to tts\to s.
\]
There remain four overlaps of the last rule with a deletion. Each line gives the overlap,
the result of the deletion, and then the result of $tst\to sts$ with its reductions:
\[
\begin{array}{lll}
ttst: & st, & tsts\to stss\to st;\\
tstt: & ts, & stst\to ssts\to ts;\\
yttst: & yst, & ytsts\to ystss\to yst;\\
tsttx: & tsx, & ststx\to sstsx\to tsx.
\end{array}
\]
Hence the system is confluent.

Let $M$ be the monoid it presents. The nine rules on $r,s,R$ make $r$ and
$R$ inverse to each other and $s$ its own inverse. The two deletions say that $yxy$ is a
two-sided inverse of $x$ and that $xyx$ is one of $y$. So $M$ is a group. In it
$r$ has order dividing $4$ and $s=r^2$, while $t=xy$ satisfies $t^2=1$ and
$tst=sts$, which for involutions is the relation $(st)^3=1$ of $S_3$. This gives
a homomorphism $G\to M$ that sends the generator of $\Z$ to $x$. Conversely, the letters
$r,s,R,x,y$ may be sent to $r,r^2,r^3,x,x^{-1}t$ in $G$, and the twelve
relations hold there. The two maps are inverse to each other on
generators, so $M\cong G$.
\end{proof}

\begin{proposition}\label{prop:inverse}
In the monoid presented by the system of Theorem~\ref{thm:main}, no letter is an inverse of
$x$ or of $y$, on either side.
\end{proposition}
\begin{proof}
Let $a$ be a letter. No rule applies to $xa$, $ax$, $ya$ or $ay$, so by confluence none of
them equals the empty word.
\end{proof}

\section{The group is not plain}\label{sec:notplain}
\begin{lemma}\label{lem:factor}
Let $s\ne1$ be an involution in a free product of groups. If $r$ commutes with
$s$, and $t^2=1$ and $tst=sts$, then $rt$ is
conjugate to an element of a free factor that contains an involution.
\end{lemma}
\begin{proof}
By cyclic reduction an involution is conjugate into a factor, so we may assume that
$s$ lies in a factor $A$. An element outside $A$ has the form $awb$, where
$a,b\in A$ and $w$ is a nonempty reduced word whose first and last syllables lie
outside $A$. If $r=awb$, then $rsr^{-1}s^{-1}=1$ gives
\[
w\,(bsb^{-1})\,w^{-1}\,(a^{-1}s^{-1}a)=1,
\]
which is impossible, because the left side is a nonempty reduced word. If $t=awb$, then $t^2=1$ gives
$w(ba)w(ba)=1$, which forces $ba=1$ for the same reason. With
$s'=a^{-1}sa\neq1$, the relation $tst=sts$ becomes
\[
w\,s'\,w\,s'^{-1}\,w^{-1}\,s'^{-1}=1,
\]
which is impossible for the same reason. So $r,t\in A$, and $A$ contains both $rt$ and the
involution $s$.
\end{proof}

\begin{proof}[Proof that $G$ is not plain]
In $M\cong G$ no rule applies to the word $s$, so it is a nontrivial involution. It
commutes with $r$, and $t=xy$ satisfies the relations of
Lemma~\ref{lem:factor}. Suppose that $G$ is plain, and count its free group as one of the
free factors. Then $rt$ is conjugate to an element of a factor that contains an involution. That
factor is not free, so it is finite and $rt$ has finite order. But no rule applies to $(rxy)^n$ for any $n\ge1$, so
all positive powers of $rt=rxy$ are nontrivial, a contradiction. This completes the proof of
Theorem~\ref{thm:main}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:conj}]
By Theorem~\ref{thm:main}, such a system presents $G$, and $G$ is not plain.
\end{proof}

\section{A weighted system for Carvalho's group}
\begin{proof}[Proof of Proposition~\ref{prop:weight}]
The idea is to give $t$ a larger weight instead of a longer spelling. Then $tst$ has weight
five and $sts$ has weight four. The rules $S\to s$ and $T\to t$ lower the weight from two
to one and from three to two. The remaining rules, apart from $tst\to sts$, delete
letters or replace two letters of weight one by a single letter of weight one.
Every rule lowers a positive integer weight, so again it suffices to check overlaps. The letters $S$ and $T$ occur in no
other rule, so these two rules overlap nothing. The first nine
rules do not overlap $tt$ or $tst$, and no left side contains another. The $27$ overlaps of the first nine rules resolve as before, and both results
of $ttt$ are $t$. The other three overlaps resolve by
\[
\begin{array}{lll}
ttst: & st, & tsts\to stss\to st;\\
tstt: & ts, & stst\to ssts\to ts;\\
tstst: & stsst\to stt\to s, & tssts\to tts\to s.
\end{array}
\]
The relations are $s=r^2$, $R=r^3$, $r^4=1$, $t^2=1$, $tst=sts$, $S=s$ and $T=t$, which
present $H$ and make $R,S,T$ the inverses of $r,s,t$. Carvalho~\cite[Proposition~3.4]{carvalho}
proved that $H$ is not plain, so both parts follow.
\end{proof}

\section{Formal verification}
The accompanying Lean development is in the
\href{https://github.com/6/clank-lab/tree/plain-group-conjecture-v1/results/plain-group-conjecture}{versioned
release of this paper}. It uses Lean~4.34.0 and the Mathlib library, and the README there gives the
commands that repeat the check. It proves
Theorem~\ref{thm:main}, Corollary~\ref{cor:conj}, Propositions~\ref{prop:weight}
and~\ref{prop:inverse} and Lemma~\ref{lem:factor}, including that $G$ and $H$ are not plain. The file
\texttt{Challenge.lean} contains the definitions and statements for
Theorem~\ref{thm:main} and Corollary~\ref{cor:conj}. Words are
elements of Mathlib's free monoid, a system is a finite list of pairs of words,
and a step replaces a left side by its right side inside a word. The proposition
\texttt{Presents R G} says that Mathlib's monoid presented by \texttt{R} is
isomorphic to the group~\texttt{G}, and \texttt{IsPlain G} says that
\texttt{G} is isomorphic to the free product of a finite family of finite
groups and a free group of finite rank. The group \texttt{Example} is $G$. It is built in
two steps: Mathlib's pushout of $\Z/4$ and the permutations of three points over $\Z/2$,
and then the coproduct of that group with an infinite cyclic group. The theorem
\texttt{Counterexample.answer} proves
\begin{gather*}
(\forall b,\ \texttt{Function.Injective (shared b)})\wedge\texttt{LengthReducing rules}\\
{}\wedge\texttt{Confluent rules}\wedge\texttt{Presents rules Example}
\wedge\neg\,\texttt{IsPlain Example}
\end{gather*}
where \texttt{rules} is the list in Theorem~\ref{thm:main} and
\texttt{shared b}, for the two values of \texttt{b}, is the map from $\Z/2$ to $\Z/4$ or to
the permutations of three points. The first clause says that both maps are injective. The theorem
\texttt{Counterexample.not\_conjecture} negates the statement that a group is plain exactly
when some finite confluent length-reducing system presents it. Proposition~\ref{prop:inverse} is
\texttt{Counterexample.no\_inverse\_letter}, with the letters $r,s,R,x,y$ numbered from $0$ to $4$.
Lemma~\ref{lem:factor} is \texttt{FreeProduct.same\_factor}, in the file \texttt{FreeProduct.lean}.

The file \texttt{Amalgam.lean} states and proves Proposition~\ref{prop:weight}. There
\texttt{HasWeightPresentation G} says that \texttt{G} has a presentation as in~(3) on
finitely many generators, each with a separate letter for its inverse. The theorem \texttt{Amalgam.answer} gives
the thirteen rules, the weights above, confluence, the presentation of $H$ and the failure
of plainness. The theorem \texttt{Amalgam.not\_weightImpliesPlain} states that such a
presentation need not make a group plain, so~(3) does not imply~(1).
The cited fact that every plain group has a finite confluent length-reducing presentation
is not formalized, and neither is anything about the implication from~(2) to~(1) over
alphabets closed under inverses. No proof uses an axiom beyond Lean's three standard ones,
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\end{document}